\documentclass[a4paper,reqno,11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xurl,booktabs}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{conjecture}{Conjecture}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\title[A counterexample to a Lang--Waldschmidt conjecture]
{A counterexample to the Lang--Waldschmidt conjecture in its product form}
\date{}

\author[Q.~Tang]{Quanyu Tang}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P. R. China}
\email{tangquanyu827@gmail.com}

\author[L.~Wu]{Lei Wu}
\address{School of Mathematics, Sichuan University, Chengdu 610064, P. R. China}
\email{leiwu0829@163.com}

\author[S.~Xu]{Shenhao Xu}
\address{Technical College for the Deaf, Tianjin University of Technology, Tianjin, P. R. China}
\email{shenhaoxu7172@stud.tjut.edu.cn}



\begin{document}
\raggedbottom

\begin{abstract}
The product form of the Lang--Waldschmidt conjecture predicts that,
for every \(\varepsilon>0\), there is a constant \(C(\varepsilon)>0\)
such that
\[
 \left|\prod_{i=1}^m a_i^{b_i}-1\right|
 \ge \frac{C(\varepsilon)^m B}
 {\left(\prod_{i=1}^m|a_i b_i|\right)^{1+\varepsilon}},
 \qquad B=\max_{1\le i\le m}|b_i|,
\]
for all \(m\ge1\) and all nonzero integers \(a_i,b_i\) with
\(\prod_i a_i^{b_i}\ne1\).
We give an explicit counterexample consisting of eight pairs of
integer polynomials. For this family, the proposed bound fails for
every \(0<\varepsilon<2/15\) and every choice of
\(C(\varepsilon)>0\), once the integer parameter is sufficiently large.
\end{abstract}

\maketitle

\section{Introduction}

For positive integers \(a_1,\ldots,a_m\) and integers
\(b_1,\ldots,b_m\), the distance of
\(\prod_i a_i^{b_i}\) from \(1\) is governed near \(1\) by the
linear form \(\Lambda=\sum_i b_i\log a_i\). Gel'fond obtained effective
bounds for two logarithms \cite[\S1.2]{Waldschmidt2000}. Baker extended
the theory to an arbitrary number of logarithms, and Fel'dman's
refinement gave lower bounds of power type in the maximum coefficient
when the bases are fixed \cite{Baker1966,Feldman1968}.
The estimates of Baker and W\"ustholz and of Matveev also quantify the
dependence on the bases \cite{BakerWustholz1993,Matveev2000}.
For example, if \(a_i\ge2\) and \(\Lambda\ne0\), Matveev's bound gives
\(\log|\Lambda|\ge -K_m(1+\log B)\prod_{i=1}^m(1+\log a_i)\),
where \(B=\max_i|b_i|\) and \(K_m>0\) is an effective constant
depending only on \(m\).
Bounds of this kind govern, for instance, gaps between integers
generated by two fixed primes \cite[\S2]{LanguascoEtAl2025}.

Lang's 1978 book set out more precise conjectures on the joint
dependence on bases and coefficients \cite[pp.~212--217]{Lang1978}.
His later expositions discuss related inequalities for gaps between
powers \cite[\S1]{Lang1990} and approximation on tori
\cite[Chapter~IX, \S7]{Lang1991}.
Waldschmidt stated the following product-form conjecture in
\cite[Conjecture~2.5, p.~257]{Waldschmidt2004}.
Etessami, Stewart, and Yannakakis used its logarithmic formulation
in their study of comparisons between succinctly represented
integers \cite[Conjecture~3.2 and Proposition~3.7]{EtessamiEtAl2014}. Pasten used a closely
related product bound as a hypothesis in his work on truncated counting
functions \cite[Conjecture~5.1 in the arXiv version]{Pasten2025}.
As noted by Etessami, Stewart, and Yannakakis
\cite[p.~9:9]{EtessamiEtAl2014}, Baker expressed doubts
about the stronger Lang--Waldschmidt conjecture
in \cite{Baker2007}.

Let \(m\ge1\) be an integer. For nonzero integers \(a_i,b_i\),
\(1\le i\le m\), write
\(r=\prod_{i=1}^m a_i^{b_i}\), \(\Delta=|r-1|\),
\(T=\prod_{i=1}^m|a_i b_i|\), and
\(B=\max_{1\le i\le m}|b_i|\).
Powers with negative exponents are taken in \(\mathbb Q^\times\).
We call the tuple \((a_i,b_i)_{i=1}^m\) admissible if
all \(a_i,b_i\) are nonzero integers and \(r\ne1\).

\begin{conjecture}[Lang--Waldschmidt]\label{conj:product}
For each \(\varepsilon>0\) there exists \(C(\varepsilon)>0\) such that
for every \(m\ge1\) and every admissible tuple,
\begin{equation}\label{eq:bound}
 \Delta\ge \frac{C(\varepsilon)^mB}{T^{1+\varepsilon}}.
\end{equation}
\end{conjecture}

We disprove Conjecture~\ref{conj:product} by constructing eight
pairs of polynomials \(a_i,b_i\in\mathbb Z[n]\),
\(1\le i\le8\).
Set \(M=617\,795\,640\) and define \(a_i(n)\) and
\(b_i(n)/M\) as in Table~\ref{tab:pairs}.
We write \(r(n),\Delta(n),T(n),B(n)\) for the quantities
associated with this family.

\begin{table}[ht]
\centering
\begin{tabular}{crl}
\toprule
\(i\) & \(a_i(n)\) & \(b_i(n)/M\)\\
\midrule
1 & \(n+60\)     & \(\phantom{-}n/120+229/459\)\\
2 & \(n+30\)     & \(-n/60-143/216\)\\
3 & \(n-30\)     & \(\phantom{-}n/60-143/216\)\\
4 & \(n-60\)     & \(-n/120+229/459\)\\
5 & \(n\)        & \(\phantom{-}94/495\)\\
6 & \(n^2-540\)  & \(\phantom{-}15625/66861\)\\
7 & \(n^2-2250\) & \(-2048/17955\)\\
8 & \(n^2-3300\) & \(-729/14168\)\\
\bottomrule
\end{tabular}
\caption{The eight pairs of integer polynomials
defining the counterexample, with \(M=617\,795\,640\).}
\label{tab:pairs}
\end{table}

\begin{theorem}\label{thm:main}
The pairs in Table~\ref{tab:pairs} are admissible for every sufficiently
large positive integer \(n\). For every fixed \(\varepsilon>0\) there
is a constant \(k_\varepsilon>0\) such that
\begin{equation}\label{eq:normalized}
 \frac{\Delta(n)T(n)^{1+\varepsilon}}{B(n)}
 \sim k_\varepsilon n^{-2+15\varepsilon}
 \qquad(n\to\infty).
\end{equation}
\end{theorem}

For any \(0<\varepsilon<2/15\), the left side of
\eqref{eq:normalized} tends to zero, whereas \eqref{eq:bound}
requires it to be at least \(C(\varepsilon)^8\).
As \(B(n)\) grows linearly, even \(\Delta(n)T(n)^{1+\varepsilon}\)
tends to zero for \(0<\varepsilon<1/15\).
The same family disproves the logarithmic formulation in
\cite[Conjecture~3.2]{EtessamiEtAl2014}, since
\(|\log r|\sim|r-1|\) as \(r\to1\) through positive values
with \(r\ne1\). It also disproves the formulation in
\cite[Conjecture~5.1 in the arXiv version]{Pasten2025}, which has
\(C(\varepsilon)B\) in the numerator: for fixed \(m=8\), this
change of constant is immaterial.

A weaker formulation in \cite[Conjecture~5.5]{AllenChowYu2023}
asserts, for fixed \(m\), positive integer bases, and nonzero
integer coefficients with \(\Lambda\ne0\), a bound of the form
\(|\Lambda|\ge(AB)^{-C_m}\), where \(A=\max_i a_i\) and
\(C_m>0\) is an effectively computable constant depending only on \(m\). Along our family, \(A(n)B(n)\) grows as a positive constant times
\(n^3\), whereas \(|\log r(n)|\) decays as a positive constant
times \(n^{-16}\). These asymptotics do not contradict that weaker
formulation, whose exponent \(C_m\) is unspecified.

The construction starts with affine factors in pairs \(x-d,x+d\).
Their logarithmic differences have expansions involving only even
powers of \(x^{-1}\) after multiplication by \(x\).
We match their Taylor coefficients with the moments of a six-node
interpolatory quadrature rule. Two moment conditions on the
polynomial whose roots are the nodes extend exactness through
degree seven. The node \(0\) contributes \(\log(x^2)=2\log x\),
so its factor can be represented by a single linear base.

Section~\ref{sec:quadrature} establishes the moment identities in
Lemma~\ref{lem:moments} and the logarithmic asymptotic in
Lemma~\ref{lem:log}. Section~\ref{sec:integers} specializes to
integers and proves Theorem~\ref{thm:main}.

\subsection*{Lean formalization}
Theorem~\ref{thm:main} and the resulting counterexample to
Conjecture~\ref{conj:product} have been formalized in Lean~4 using
Mathlib. The formalization is available on~\href{https://github.com/QuanyuTang-alt/lang-waldschmidt-product-lean}{GitHub}.

\subsection*{Statement on AI usage}
The authors acknowledge the use of AI tools for
exploratory discussions and language refinement
during the preparation of this work. The counterexample presented in this paper was found by GPT-6.2 Sol. Codex and Doubao assisted with the Lean~4
formalization of the main theorem of this paper.

\section{Quadrature and the logarithmic form}\label{sec:quadrature}

Let \(Y=\{0,3/20,1/4,5/8,11/12,1\}\) and
\(P(t)=\prod_{y\in Y}(t-y)\).
Define a rational linear functional \(L\) on \(\mathbb Q[t]\) by
\(L(t^j)=(4^{-j}-1)/(2j+1)\) for \(j\ge0\). Use the Lagrange
interpolation weights and the associated error functional
\[
 w_y=L\!\left(\frac{P(t)}{(t-y)P'(y)}\right),\qquad
 E(f)=L(f)-\sum_{y\in Y}w_y f(y).
\]
Here \(f\in\mathbb Q[t]\), and exactness through a given degree means
that \(E\) vanishes on every polynomial of at most that degree.
We use the polynomial-division argument underlying the standard
quadrature exactness criterion \cite[Theorem~1.45]{Gautschi2004}.
The argument requires only linearity and is included below.

\begin{lemma}\label{lem:moments}
For every \(f\in\mathbb Q[t]\) of degree at most seven,
we have \(E(f)=0\). Moreover,
\(E(t^8)=-23/921600\).
\end{lemma}

\begin{proof}
Lagrange interpolation gives exactness through degree five.
To check the two further conditions, write
\(U(t)=t(t-1)(t-1/4)(t-3/20)\) and \(I_j=L(t^jU(t))\) for \(j\ge0\).
The monomial formula for \(L\) gives
\[
 1228800(I_0,I_1,I_2,I_3,I_4)
   =(16640,11840,8720,6660,5241).
\]
In particular, prescribing the four roots of \(U\) leaves a monic
quadratic \(t^2-St+R\). Solving \(I_{j+2}-SI_{j+1}+RI_j=0\)
for \(j=0,1\) gives \(S=37/24\), \(R=55/96\), and hence
\(t^2-St+R=(t-5/8)(t-11/12)\).
Thus \(L(P)=L(tP)=0\). The same combination at \(j=2\) gives
\(L(t^2P)=-23/921600\).

For \(\deg f\le7\), division by \(P\) leaves a remainder of degree
at most five and a quotient of degree at most one. The remainder
has zero error and the quotient times \(P\) has zero \(L\)-value
and vanishes at the nodes. For \(f=t^8\) the quotient is monic
of degree two, so the error is \(L(t^2P)\).
\end{proof}

For \(y\in Y\setminus\{1/4,1\}\), put \(c_y=w_y/2\), and set
\(c_{1/4}=(w_{1/4}-1)/2\), \(c_1=(w_1+1)/2\). For \(x>1\) define
\[
 F(x)=x\log\frac{x-1/2}{x+1/2}
       -\frac{x}{2}\log\frac{x-1}{x+1}
       +\sum_{y\in Y}c_y\log(x^2-y).
\]
All logarithms here are real.

\begin{lemma}\label{lem:log}
As \(x\to+\infty\),
\begin{equation}\label{eq:leading}
 F(x)=-\frac{23}{14745600}\,x^{-16}+O(x^{-18}).
\end{equation}
\end{lemma}

\begin{proof}
The two logarithmic differences together give
\(-\sum_{j\ge0} L(t^j)x^{-2j}\) by the Taylor series for
\(\log(1+z)\). Their constant term vanishes since \(L(1)=0\).
Exactness on constants gives
\(\sum_y c_y=\frac12\sum_y w_y=0\), so the common term
\(2\log x\) from the remaining logarithms cancels. At each \(j\ge1\),
the coefficient of \(x^{-2j}\), multiplied by \(2j\), is
\[
\begin{aligned}
 -2jL(t^j)-2\sum_{y\in Y}c_y y^j
 &= -2jL(t^j)-\sum_{y\in Y}w_y y^j-1+4^{-j} \\
 &= E(t^j),
\end{aligned}
\]
where the last equality uses \((2j+1)L(t^j)=4^{-j}-1\).
Thus \(F(x)=\sum_{j\ge1}E(t^j)x^{-2j}/(2j)\) for \(x>1\).
Since \(|y|\le1\), we have
\(|E(t^j)|\le1+\sum_{y\in Y}|w_y|\) for all \(j\ge0\).
Comparison with a geometric series shows that the tail starting at
\(j=9\) is \(O(x^{-18})\) as \(x\to+\infty\).
Lemma~\ref{lem:moments} now gives the coefficient
\(-23/(16\cdot921600)\) at \(x^{-16}\).
\end{proof}

\section{Integer specialization}\label{sec:integers}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Factor \(x^2-y\) at \(y=1/4,1\), and use
\(\log(x^2)=2\log x\) at \(y=0\). The resulting linear bases
\(x+1,x+1/2,x-1/2,x-1,x\) have exponents
\(c_1+x/2,c_{1/4}-x,c_{1/4}+x,c_1-x/2,2c_0\).
The remaining bases \(x^2-y\), for \(y=3/20,5/8,11/12\), have
constant exponents \(c_y\).

Set \(x=n/60\). Multiply the linear bases by \(60\) and the quadratic
bases by \(60^2\), and multiply the exponents by \(M\). This gives
Table~\ref{tab:pairs} by the formula for \(w_y\). For instance, the
exponent on \(n\) is \(M L(P(t)/(tP'(0)))=94M/495\).
The number \(M\) is the least common multiple of the denominators
in the table, so all exponents are integers when \(n\) is an integer.
The dilation adds
\(2M(\sum_y c_y)\log 60=0\) to the logarithmic form. Thus for \(n>60\),
\(\log r(n)=M F(n/60)\).
The bases are positive and the exponents are nonzero for every
integer \(n>60\). By \eqref{eq:leading}, \(\log r(n)\) has a negative
leading term of order \(n^{-16}\). Hence \(r(n)\ne1\) for all
sufficiently large \(n\), and \(\Delta(n)\sim d n^{-16}\), with
\(d=23M\cdot60^{16}/14745600>0\). Here we use \(e^z-1\sim z\)
as \(z\to0\).

The five monic linear bases and three monic quadratic bases give
\(\prod_i a_i(n)\sim n^{11}\). Four exponents are affine with
nonzero slopes and four are nonzero constants. Hence
\(T(n)\sim W n^{15}\) for a constant \(W>0\), and
\(B(n)\sim Mn/60\). Together these asymptotics give
\eqref{eq:normalized}, with \(k_\varepsilon=60d W^{1+\varepsilon}/M>0\).
\end{proof}

\section*{Acknowledgments}
The authors thank Haochen Tu for his assistance with the literature search.

\end{document}